\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Gauss}{\mathcal G}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\avg}[1]{\left\langle #1\right\rangle_{\theta}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Rea}{Re}

\title{Sharp quartic Gaussian stability\\ at the planar Strichartz threshold}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that Gaussians are strict local maximizers, modulo symmetries,
for the planar Schr\"odinger Strichartz inequality with time exponent
three and space exponent six. At this pair the second variation has a
two-dimensional complex kernel normal to the Gaussian manifold.
The relative deficit of the cubed norm controls the fourth power of
the relative \(L^2\) distance to this manifold with sharp asymptotic
constant \(43/342\).
We characterize all sequences attaining this limit by their degree-three
Hermite component and an explicit degree-six correction. The proof
expands to fourth order along the kernel and to second order in its
orthogonal complement, with a uniform error for arbitrary \(L^2\) data.
\end{abstract}

\section{Introduction}

For the free Schr\"odinger evolution \(U(t)=e^{it\Delta/2}\) on \(\R^2\),
the Strichartz estimates give
\[
 \norm{U(t)f}_{L^q_t L^r_x}\le C_{q,r}\norm f_2,
 \qquad \frac{2}{q}+\frac{2}{r}=1,\qquad 2<r<\infty .
\]
The role of Gaussians in the sharp inequality depends on the exponents.
For the diagonal pair \((4,4)\), Foschi \cite{Foschi} identified the
Gaussians as the full class of nonzero maximizers. For mixed norms,
Gon{\c c}alves, Negro and Oliveira e Silva \cite[Theorem~1.2]{GNO}
proved quadratic local stability of planar Gaussians for \(2<r<6\)
and failure of local maximality for \(6<r<\infty\).
At \(r=6\) their spectral calculation
\cite[Proposition~2.11 and Remark~3.2]{GNO} gives a complex
two-dimensional kernel of the second variation even after removal of
the Gaussian symmetries.

We resolve the planar threshold case left open in
\cite[Remark~1.3(c)]{GNO}. At \((q,r)=(3,6)\) the deficit controls the
fourth power of the distance to the Gaussian manifold locally. Even
with the first-order direction fixed in the kernel, the leading
coefficient of the deficit depends on the second-order correction
to the data. We determine the optimal correction in every direction.

\subsection{The deficit and its minimizing sequences}

All functions are complex valued. We use the \(L^2(\R^2)\) inner
product linear in its first argument. Put
\[
 g(x)=\pi^{-1/2}e^{-|x|^2/2},\qquad
 \Gauss=\bigl\{c e^{-z|x-a|^2+ib\cdot x}:
   c,z\in\C,\ \Rea z>0,\ a,b\in\R^2\bigr\}.
\]
Thus \(\norm g_2=1\). For \(f\in L^2(\R^2)\) write
\[
 S(f)=\norm{U(t)f}_{L^3_t L^6_x}^3
 =\int_{\R}\left(\int_{\R^2}|U(t)f(x)|^6\,dx\right)^{1/2}dt .
\]
We have \(S(g)=1/\sqrt3\). For \(f\ne0\) define
\[
 d(f)=\frac{\dist_2(f,\Gauss)}{\norm f_2},
 \qquad D(f)=1-\frac{S(f)}{S(g)\norm f_2^3}.
\]
The symmetries used below are nonzero scalar multiplication,
translation, modulation, orthogonal coordinate change, unitary dilation
and free evolution. They preserve \(d\) and \(D\).

Set \(\zeta=x_1+ix_2\) and \(\rho=|\zeta|^2\). On \(\C^2\) the dot
product is bilinear and \(|v|^2=v\cdot\bar v\). Define
\[
 \begin{aligned}
 T&=g\,\Span_{\C}\{1,x_1,x_2,\rho-1\},&
 P_v(x)&=(v\cdot x)(\rho-2),\\
 K&=\{P_vg:v\in\C^2\},&
 W&=(T\oplus K)^\perp .
 \end{aligned}
\]
Here \(T\) is the tangent space to \(\Gauss\) at \(g\), and \(K\)
is the kernel of the quadratic deficit on \(T^\perp\). We use the
coordinates
\[
 \alpha=\frac{v_1-iv_2}{\sqrt2},\quad
 \beta=\frac{v_1+iv_2}{\sqrt2},\quad
 |\alpha|^2+|\beta|^2=|v|^2,\quad 2\alpha\beta=v\cdot v .
\]
In terms of the normalized Hermite polynomials
\[
 \begin{aligned}
 H_{21}&=\frac{\zeta(\rho-2)}{\sqrt2},&
 H_{12}&=\overline{H_{21}},\\
 H_{42}&=\frac{\zeta^2(\rho^2-8\rho+12)}{\sqrt{48}},&
 H_{24}&=\overline{H_{42}},\\
 H_{33}&=\frac{\rho^3-9\rho^2+18\rho-6}{6},
 \end{aligned}
\]
we have \(P_v=\alpha H_{21}+\beta H_{12}\) and \(\norm{P_vg}_2=|v|\).
We define the second-order correction \(Z_v\in W\) by
\begin{equation}\label{eq:Z}
 Z_v=g\left[
 \frac{11\sqrt3}{19}\bigl(\alpha^2 H_{42}+\beta^2 H_{24}\bigr)
   +\frac75\alpha\beta H_{33}\right].
\end{equation}

\begin{theorem}\label{thm:main}
The sharp local asymptotic constant is
\begin{equation}\label{eq:limit}
 \lim_{\varepsilon\downarrow0}\ \inf_{0<d(f)\le\varepsilon}
             \frac{D(f)}{d(f)^4}=\frac{43}{342}.
\end{equation}
Let \(0<d(f_j)\to0\). For all sufficiently large \(j\), the nearest
Gaussian to \(f_j\) exists and is unique. Apply any composition of the
above symmetries taking this Gaussian to \(g\), and write the transformed
data as
\begin{equation}\label{eq:decomp}
 g+h_j=g+s_j P_{v_j}g+w_j,\qquad
 h_j\perp T,\quad s_j\ge0,\quad |v_j|=1,\quad w_j\in W .
\end{equation}
Then \(\norm{h_j}_2\to0\). The quotient \(D(f_j)/d(f_j)^4\) tends to
\(43/342\) if and only if \(s_j>0\) eventually and
\begin{equation}\label{eq:criteria}
 v_j\cdot v_j\longrightarrow0,\qquad
 \norm{w_j-s_j^2 Z_{v_j}}_2=o(s_j^2).
\end{equation}
Equivalently, after orthogonal changes of the spatial coordinates
depending on \(j\), the two limits in \eqref{eq:criteria} become
\[
 v_j\longrightarrow v_*:=\frac{(1,i)}{\sqrt2},\qquad
 \frac{w_j}{s_j^2}\longrightarrow\frac{11\sqrt3}{19}H_{42}g
 \quad\text{in }L^2(\R^2).
\]
There is no rate requirement on the convergence of \(v_j\).
\end{theorem}

The estimate underlying the theorem distinguishes the two orders of
vanishing. For a small \(h\perp T\) write \(h=sP_vg+w\) as
in \eqref{eq:decomp}, so \(s=\norm{\Pi_K h}_2\) with \(\Pi_K\) the
orthogonal projection onto \(K\). When \(s=0\) any unit \(v\) will do.

\begin{proposition}\label{prop:local}
There exist \(c,C,\eta>0\) such that whenever \(\norm h_2<\eta\),
\(h\perp T\), one has
\begin{equation}\label{eq:local}
 c\bigl(s^4+\norm w_2^2\bigr)\le D(g+h)
       \le C\bigl(s^4+\norm w_2^2\bigr).
\end{equation}
In particular, the nonzero Gaussians are strict local maximizers
modulo symmetries of \(S(f)/\norm f_2^3\).
\end{proposition}

\subsection{Outline of the proof}

The possibility of quartic stability in the presence of extra zero
modes also arises for Sobolev inequalities, as in the work of Frank
\cite{Frank} and of Frank and Peteranderl \cite{FrankPeteranderl}.
In the present problem the time exponent introduces a regularity issue.
After a lens transform the functional is the time integral of the cube
of a spatial norm. The Strichartz estimate gives only three powers of
time integrability for a general perturbation. An integrated Taylor
remainder involving its fourth power would therefore lack the required
bound.

We use Hermite coordinates, following the approach to Strichartz
estimates in \cite{Goncalves,GNO}. The kernel evolves by a single time
frequency and has uniformly bounded spatial norm. This allows us to
expand to fourth order on \(K\) while retaining a cubic error in \(w\).
The interaction linear in \(w\) and quadratic in \(s\) selects only
Hermite degree six. Completing the square in that degree gives, for
\(N(f)=\norm f_2^3D(f)\),
\begin{equation}\label{eq:normal}
 \begin{aligned}
 N(g+h)={}&s^4\left(\frac{43}{342}
              +\frac{461}{2565}|v\cdot v|^2\right)+Q(w-s^2 Z_v)\\
          &+O\bigl((s+\norm w_2)(s^4+\norm w_2^2)\bigr),
 \end{aligned}
\end{equation}
where \(Q\) is the quadratic part of the deficit and
\(Q(w)\ge\norm w_2^2/9\) on \(W\). The error is uniform over the
unit sphere of \(K\) and all small \(w\in W\). For example, in the
direction \(v_*\) the straight line \(g+sP_{v_*}g\) gives the limiting
quotient \(5/6\). Adding \(s^2 Z_{v_*}\) lowers it to \(43/342\).

\section{Normalization by the nearest Gaussian}\label{sec:geometry}

We record first the boundedness of \(S(f)^{1/3}\) on \(L^2\), a
standard Strichartz estimate \cite{KeelTao}. For \(t\ne0\) the free
kernel is \((2\pi it)^{-1}e^{i|x|^2/(2t)}\), by Fourier inversion with
Gaussian damping. Interpolation of the \(L^1\) to \(L^\infty\) bound
with unitarity gives
\[
 \norm{U(t)f}_6\le C|t|^{-2/3}\norm f_{6/5}.
\]
For \(F\) smooth and compactly supported in spacetime, put
\(a(t)=\norm{F(t,\cdot)}_{6/5}\). By the group law and the
one-dimensional Hardy--Littlewood--Sobolev inequality,
\[
 \left\|\int_\R U(-t)F(t)\,dt\right\|_2^2
 \le C\iint_{\R^2}\frac{a(t)a(u)}{|t-u|^{2/3}}\,dt\,du
 \le C\norm a_{3/2}^2 .
\]
Duality and density yield
\begin{equation}\label{eq:str}
 S(f)^{1/3}\le C\norm f_2 .
\end{equation}
The extension agrees distributionally with the unitary evolution
by convergence in \(L^2\) on bounded time intervals.

The symmetries in the introduction act by similarities of \(L^2\).
For \(M_b f(x)=e^{ib\cdot x}f(x)\) and
\(\mathcal D_\lambda f(x)=\lambda f(\lambda x)\), \(\lambda>0\),
Fourier transformation gives
\[
 \begin{aligned}
 U(t)M_b f(x)&=e^{ib\cdot x-it|b|^2/2}(U(t)f)(x-tb),\\
 U(t)\mathcal D_\lambda f(x)&=\lambda(U(\lambda^2t)f)(\lambda x).
 \end{aligned}
\]
Changes of variables now show that \(S\) is invariant under the unitary
symmetries, with \(U(t_0)\) acting by time translation. Multiplication by
\(c\in\C\setminus\{0\}\) multiplies \(S\) by \(|c|^3\).
All symmetries preserve \(\Gauss\) setwise. For the evolution this
follows from the modulation formula and
\[
 U(t)e^{-z|x|^2}=(1+2itz)^{-1}
      \exp\left(-\frac{z|x|^2}{1+2itz}\right),\qquad \Rea z>0 .
\]
The reciprocal of the new parameter is \(1/z+2it\), with positive
real part. After removing the translation and modulation we can thus
make the parameter real by a time shift, then use a dilation and a
scalar to obtain \(g\). This proves transitivity on
\(\Gauss\setminus\{0\}\) and invariance of \(D\) and \(d\).

\begin{lemma}\label{lem:projection}
For \(d(f)\) sufficiently small there is a unique nearest Gaussian
\(G\) to \(f\), and \(G\ne0\). A symmetry taking \(G\) to \(g\) takes
\(f\) to \(g+h\) with \(h\perp T\) and
\begin{equation}\label{eq:dist}
 d(f)^2=\frac{\norm h_2^2}{1+\norm h_2^2}.
\end{equation}
Conversely, \(g\) is the unique nearest Gaussian to every \(g+h\) with
\(h\perp T\) and \(\norm h_2\) sufficiently small.
\end{lemma}

\begin{proof}
Use the parametrization \(\Psi(p)=c\gamma_{u,k,a,b}\), where
\(p=(c,u,k,a,b)\), \(c\ne0\), \(u>0\), \(k\in\R\), \(a,b\in\R^2\), and
\[
 \gamma_{u,k,a,b}(x)=\left(\frac u\pi\right)^{1/2}
 \exp\left(-\tfrac12(u+ik)|x-a|^2+ib\cdot x\right).
\]
Each \(\gamma_{u,k,a,b}\) has unit norm. Gaussian domination gives
smoothness into \(L^2\) near \(p_0=(1,1,0,0,0)\), where
\(\Psi(p_0)=g\). Differentiating in the real and imaginary parts of
\(c\), then in \(u,k,a_j,b_j\), gives at \(p_0\)
\[
 g,\quad ig,\quad \tfrac12(1-\rho)g,\quad
 -\tfrac i2\rho g,\quad x_j g,\quad ix_jg\quad (j=1,2).
\]
These vectors are real-linearly independent and span \(T\) over \(\R\).

We claim that \(\Psi(p_\ell)\to g\) forces \(p_\ell\to p_0\).
Indeed \(|c_\ell|\to1\) and
\(|\langle\gamma_{u_\ell,k_\ell,a_\ell,b_\ell},g\rangle|\to1\).
Suppress the index and put \(A=1+u\). Completing the square gives
\[
 |\langle\gamma_{u,k,a,b},g\rangle|
 =\frac{2\sqrt u}{A}\,e^{-u|a|^2/(2A)}
  \frac{A}{\sqrt{A^2+k^2}}\,
  \exp\left(-\frac{A|b+ka/A|^2}{2(A^2+k^2)}\right).
\]
All four factors are at most one. The first forces \(u\to1\),
the next two give \(a\to0\) and \(k\to0\), and the last gives \(b\to0\).
Continuity then yields \(c\to1\).

At \((g,p_0)\) the real Hessian in \(p\) of
\(\norm{f-\Psi(p)}_2^2\) is twice the Gram matrix of the displayed
derivatives for \(\Rea\langle\cdot,\cdot\rangle\). It stays positive
definite on a small closed parameter ball about \(p_0\) for \(f\)
close to \(g\). By the claim, the images of parameters outside the
interior of the ball, together with the zero Gaussian, have positive
distance from \(g\). Take \(\norm{f-g}_2\) smaller than a third of this
distance. Compactness of the ball then gives a minimum in its interior,
and strict convexity gives uniqueness. For \(f=g+h\), \(h\perp T\),
the center \(p_0\) is stationary, proving the converse.

Finally, if \(d(f)<\epsilon\) for small \(\epsilon>0\), take
\(G_0\in\Gauss\) with \(\norm{f-G_0}_2<\epsilon\norm f_2\).
A symmetry taking \(G_0\) to \(g\) brings \(f\) within
\(\epsilon/(1-\epsilon)\) of \(g\). The local conclusion transports
back by similarity. After mapping the actual minimizer to \(g\),
stationarity gives real orthogonality of \(h\) to \(T\), hence complex
orthogonality since \(iT=T\). Now \(\norm{g+h}_2^2=1+\norm h_2^2\)
and invariance of \(d\) proves \eqref{eq:dist}.
\end{proof}

\section{Hermite coordinates and the lens transform}\label{sec:lens}

Let \(\mu_a(dx)=(a/\pi)e^{-a\rho}\,dx\) for \(a>0\), and denote
expectation by \(\E_a\), with \(\E=\E_3\). Polar integration gives
\begin{equation}\label{eq:moments}
 \E_a(\zeta^p\bar\zeta^q)=\mathbf{1}_{p=q}\frac{p!}{a^p}
 \qquad(p,q\ge0).
\end{equation}
The generating function for our Hermite polynomials is
\begin{equation}\label{eq:generating}
 \mathcal B(u,v;x)=e^{u\zeta+v\bar\zeta-uv}
 =\sum_{p,q\ge0}\frac{u^pv^q}{\sqrt{p!q!}}H_{pq}(x),
\end{equation}
where \(u,v\) in \(\mathcal B\) are scalar variables. In particular,
\[
 H_{pq}=\frac{1}{\sqrt{p!q!}}
 \sum_{j=0}^{\min(p,q)}(-1)^j j!\binom pj\binom qj
             \zeta^{p-j}\bar\zeta^{q-j}.
\]
The degree is \(p+q\) and the angular frequency is \(p-q\).
Since \(\overline{H_{pq}}=H_{qp}\) and
\(\E_1[\mathcal B(u,v)\mathcal B(u',v')]=e^{uv'+vu'}\),
coefficient comparison gives orthonormality of \(H_{pq}g\) in \(L^2\).
The leading monomials show that the \(H_{pq}\) span all polynomials.
If \(F\in L^2(\mu_1)\) annihilates the polynomials, the Fourier
transform of \(F\,d\mu_1\) is entire by Cauchy--Schwarz and Gaussian
exponential integrability. All its Taylor coefficients vanish, so
Fourier uniqueness gives \(F=0\). This proves completeness.
As \(H_{11}=\rho-1\), the indices for \(T\) are
\((0,0),(1,0),(0,1),(1,1)\), and those for \(K\) are \((2,1),(1,2)\).
This justifies the orthogonal decomposition \eqref{eq:decomp}.

For a finite sum \(f=\sum f_{pq}H_{pq}g\), put
\[
 Lf(\theta,y)=\sum_{p,q}f_{pq}e^{-i(p+q)\theta}H_{pq}(y).
\]
We write \(\avg{\cdot}\) for the average on the circle with measure
\(d\theta/(2\pi)\), and use the mixed space
\(X=L^3_\theta L^6(\mu_3)\) with this time measure.

\begin{lemma}\label{lem:lens}
The map \(L\) extends boundedly from \(L^2(\R^2)\) to \(X\), and
\begin{equation}\label{eq:F}
 S(g)=\frac{1}{\sqrt3},\qquad
 \F(f):=\frac{S(f)}{S(g)}=\avg{\bigl(\E|Lf|^6\bigr)^{1/2}}=\norm{Lf}_X^3.
\end{equation}
\end{lemma}

\begin{proof}
For \(|\theta|<\pi/2\), set \(t=\tan\theta\),
\(R=(1+t^2)^{1/2}\), \(y=x/R\). For finite sums one has
\begin{equation}\label{eq:lens}
 U(t)f(x)=R^{-1}e^{it|y|^2/2-i\theta}g(y)Lf(\theta,y).
\end{equation}
Indeed, by Gaussian integration,
\[
 \begin{aligned}
 \frac{U(t)(g\mathcal B(u,v;\cdot))(x)}{U(t)g(x)}
 &=\exp\left(\frac{u\zeta(x)+v\bar\zeta(x)}{1+it}
            +\left(\frac{2it}{1+it}-1\right)uv\right)\\
 &=\mathcal B(e^{-i\theta}u,e^{-i\theta}v;y).
 \end{aligned}
\]
Comparing coefficients and using the formula for \(U(t)g\) gives
\eqref{eq:lens}. The Jacobians \(dx=R^2\,dy\) and
\(dt=R^2\,d\theta\) cancel the scaling in \(S\).
Since \(g^6\,dy=(3\pi^2)^{-1}d\mu_3\) and
\(Lf(\theta+\pi,y)=Lf(\theta,-y)\), the spatial norm is
\(\pi\)-periodic in \(\theta\). Thus
\(S(g)=\pi(\int_{\R^2}g^6\,dy)^{1/2}=1/\sqrt3\), and we obtain
\eqref{eq:F} for finite sums. The bound \eqref{eq:str} and density
give the extension and the identity for general \(f\).
\end{proof}

\section{A uniform expansion for general perturbations}\label{sec:taylor}

In this section \(\norm{\cdot}_6\) denotes the spatial norm in
\(L^6(\mu_3)\). Consider the functional
\[
 \Phi(A)=\bigl(\E|A|^6\bigr)^{1/2}=\norm A_6^3
\]
on this complex space, with Fr\'echet derivatives taken over \(\R\).

\begin{lemma}\label{lem:spatial}
For \(A\ne0\) and \(1\le j\le5\),
\begin{equation}\label{eq:derivatives}
 \norm{D^j\Phi(A)}_{\mathrm{op}}\le C_j\norm A_6^{3-j}.
\end{equation}
The second derivative extends continuously to zero and is globally
Lipschitz. Uniformly for \(A,B\in L^6(\mu_3)\),
\begin{equation}\label{eq:spatial}
 \Phi(A+B)=\Phi(A)+D\Phi(A)[B]+\tfrac12D^2\Phi(A)[B,B]
                +O(\norm B_6^3).
\end{equation}
\end{lemma}

\begin{proof}
The real polynomial \(J(A)=\E|A|^6\) satisfies
\(\norm{D^kJ(A)}_{\mathrm{op}}\le C_k\norm A_6^{6-k}\)
for \(1\le k\le6\) by H\"older's inequality. A chain rule term for
\(J^{1/2}\) with \(\ell\) factors of derivatives of \(J\) of total
order \(j\) is bounded by
\(C_j\norm A_6^{3-6\ell}\norm A_6^{6\ell-j}\).
This gives \eqref{eq:derivatives}. The bounds for \(\Phi\) and its
first two derivatives imply successively that \(D\Phi(0)\) and
\(D^2\Phi(0)\) exist, vanish and are continuous at zero.
The bound for \(D^3\Phi\) gives the Lipschitz estimate along any
segment avoiding zero. A segment passing through zero can be split
there by continuity. The integral remainder
\[
 \int_0^1(1-u)
 \bigl(D^2\Phi(A+uB)-D^2\Phi(A)\bigr)[B,B]\,du
\]
is therefore bounded in absolute value by
\(C\norm B_6^3\int_0^1u(1-u)\,du\), proving \eqref{eq:spatial}.
\end{proof}

Let \(R_k(z)\) be the terms homogeneous of degree \(k\) in
\(\E|1+z|^6-1\). We need
\begin{equation}\label{eq:R}
 \begin{aligned}
 R_1(z)&=3\E(z+\bar z),\\
 R_2(z)&=9\E|z|^2+3\E(z^2+\bar z^2),\\
 R_3(z)&=\E(z^3+\bar z^3)+9\E(z^2\bar z+z\bar z^2),\\
 R_4(z)&=3\E(z^3\bar z+z\bar z^3)+9\E|z|^4 .
 \end{aligned}
\end{equation}
Write \(F_k(z)=D^k\Phi(1)[z,\ldots,z]/k!\). Expanding the square root
at one gives, with the argument suppressed,
\begin{equation}\label{eq:polynomials}
 \begin{aligned}
 F_1&=\tfrac12 R_1,\\
 F_2&=\tfrac12 R_2-\tfrac18 R_1^2,\\
 F_3&=\tfrac12 R_3-\tfrac14 R_1R_2+\tfrac1{16}R_1^3,\\
 F_4&=\tfrac12 R_4-\tfrac18(2R_1R_3+R_2^2)
                +\tfrac3{16}R_1^2R_2-\tfrac5{128}R_1^4 .
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:expansion}
Let \(h=sP_vg+w\) be as in \eqref{eq:decomp}, and set
\[
 r=\norm w_2,\qquad Y(\theta,y)=e^{-3i\theta}P_v(y),\qquad B=Lw.
\]
Uniformly for \(s+r\) sufficiently small,
\begin{equation}\label{eq:expansion}
 \begin{aligned}
 \F(g+h)={}&1+\avg{F_1(sY+B)}+\avg{F_2(sY+B)}\\
 &+s^3\avg{F_3(Y)}+s^4\avg{F_4(Y)}
       +s^2\avg{DF_3(Y)[B]}\\
 &+O(s^5+s^3r+sr^2+r^3).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
The explicit polynomial \(P_v\) gives
\(\sup_{\theta,\,|v|=1}\norm Y_6<\infty\). Hence for small \(s\)
we have \(1/2\le\norm{1+\sigma Y}_6\le3/2\) whenever
\(0\le\sigma\le s\). Apply \eqref{eq:spatial} at \(A=1+sY\)
for almost every \(\theta\). Taylor expansion along this segment,
using \eqref{eq:derivatives}, gives
\[
 \begin{aligned}
 \Phi(1+sY)&=1+\sum_{k=1}^4s^k F_k(Y)+O(s^5),\\
 D\Phi(1+sY)[B]&=F_1(B)+s\,DF_2(Y)[B]+s^2 DF_3(Y)[B]
                       +O(s^3\norm B_6),\\
 \tfrac12D^2\Phi(1+sY)[B,B]&=F_2(B)+O(s\norm B_6^2).
 \end{aligned}
\]
The term \(s\,DF_2(Y)[B]\) combines with \(s^2F_2(Y)+F_2(B)\)
to give \(F_2(sY+B)\). For \(1\le j\le3\), H\"older's inequality
on the probability space in time and Lemma~\ref{lem:lens} yield
\[
 \avg{\norm{B(\theta,\cdot)}_6^j}\le\norm B_X^j\le C^j r^j .
\]
This integrates the three displayed errors and the cubic remainder
in \eqref{eq:spatial}, proving \eqref{eq:expansion}. In particular
the estimate allows \(\norm{B(\theta,\cdot)}_6\) to be arbitrarily
large on small sets of times.
\end{proof}

\section{The quadratic deficit}\label{sec:gap}

For \(h\perp T\) define
\[
 Q(h)=\tfrac32\norm h_2^2-\avg{F_2(Lh)}.
\]
We give the spectral calculation in our normalization. In addition
to identifying the zero modes, we will need the weights of three
specific modes of degree six.

\begin{proposition}\label{prop:gap}
For \(h=\sum h_{pq}H_{pq}g\) orthogonal to \(T\),
\(\avg{F_1(Lh)}=0\) and
\begin{equation}\label{eq:spectrum}
 Q(h)=\sum_{p+q>0}\lambda_{pq}|h_{pq}|^2,\qquad
 \lambda_{pq}=\tfrac32-\tfrac92 A_{pq}+\tfrac94 |b_{pq}|^2,
\end{equation}
where \(A_{pq}=\E|H_{pq}|^2\) and \(b_{pq}=\E H_{pq}\).
In particular, for \(h=sP_vg+w\) as in \eqref{eq:decomp},
\begin{equation}\label{eq:gap}
 Q(h)=Q(w),\qquad \tfrac19\norm w_2^2\le Q(w)\le\tfrac32\norm w_2^2 .
\end{equation}
The lower bound is attained by \(H_{22}g\), and
\begin{equation}\label{eq:weights}
 \lambda_{42}=\lambda_{24}=\frac{19}{27},\qquad
 \lambda_{33}=\frac5{27}.
\end{equation}
\end{proposition}

\begin{proof}
First suppose the sum is finite. All time frequencies in \(Lh\) are
strictly negative. Thus the linear term averages to zero, as do
products of two unconjugated terms. Equations \eqref{eq:R} and
\eqref{eq:polynomials} give
\[
 \avg{F_2(Lh)}=\tfrac92\avg{\E|Lh|^2}
                   -\tfrac94\avg{|\E Lh|^2}.
\]
Time averaging pairs terms of equal degree. Within each degree the
angular frequencies \(p-q\) are distinct, and only \(p=q\) can
have nonzero spatial mean. This gives \eqref{eq:spectrum}. The
averaged linear and quadratic forms are continuous on \(X\) by
H\"older's inequality, so the identities extend by density.

The entries admit the formulas
\begin{equation}\label{eq:entries}
 b_{pq}=\mathbf{1}_{p=q}(-2/3)^p,\qquad
 A_{pq}=3^{-(p+q)}\sum_{j=0}^{\min(p,q)}\binom pj\binom qj4^j .
\end{equation}
Indeed, \eqref{eq:moments} gives
\[
 \begin{aligned}
 \E\mathcal B(u,v)&=e^{-2uv/3},\\
 \E[\mathcal B(u,v)\mathcal B(u',v')]
 &=\exp\bigl((-2uv-2u'v'+uv'+vu')/3\bigr).
 \end{aligned}
\]
In the coefficient of \(u^pv^q(u')^q(v')^p\), the powers of \(uv\)
and \(u'v'\) must coincide. Denoting this power by \(j\) and
multiplying the coefficient by \(p!q!\) gives \(A_{pq}\).

For fixed \(n=p+q\) and \(p\le q\), \(A_{pq}\) increases weakly
as \(p\) approaches \(\lfloor n/2\rfloor\). In fact for \(p+1\le q\)
and \(0\le j\le p\) the ratio of the binomial products for
\((p+1,q-1)\) and \((p,q)\) is
\[
 \frac{(p+1)(q-j)}{q(p+1-j)}\ge1 ,
\]
and any new term is nonnegative. For \(n\le7\) the following table
lists the central pair \(p=\lfloor n/2\rfloor\), \(q=n-p\), and
the largest off-center value of \(A\) for even \(n\).
\[
 \begin{array}{c|c|c|c|c}
 n &(p,q)& A_{pq}&\lambda_{pq}& A_{p-1,q+1}\ (n\ \text{even})\\ \hline
 1&(0,1)&1/3&0&-\\
 2&(1,1)&5/9&0&1/9\\
 3&(1,2)&1/3&0&-\\
 4&(2,2)&11/27&1/9&13/81\\
 5&(2,3)&73/243&4/27&-\\
 6&(3,3)&245/729&5/27&43/243\\
 7&(3,4)&593/2187&68/243&-
 \end{array}
\]
For \(n=3\) the remaining pair up to interchange has \(A_{03}=1/27\).
The table gives \eqref{eq:weights}. It also shows that through degree
seven the only zero modes on \(T^\perp\) are those in \(K\), and
each other eigenvalue there is at least \(1/9\).

For \(p+q\ge8\), taking the constant Fourier coefficient in
\eqref{eq:entries} yields
\[
 \begin{aligned}
 A_{pq}
 &=\int_0^{2\pi}\left(\frac{1+2e^{it}}3\right)^p
          \left(\frac{1+2e^{-it}}3\right)^q\frac{dt}{2\pi}\\
 &\le\int_0^{2\pi}\left|\frac{1+2e^{it}}3\right|^8\frac{dt}{2\pi}
   =\frac{1921}{6561}<\frac{25}{81}.
 \end{aligned}
\]
Here the base has modulus at most one, and the degree-eight integral
equals \(A_{44}\). Thus \(\lambda_{pq}\ge1/9\) throughout the tail.
Finally \(|b_{pq}|^2\le A_{pq}\) gives the upper bound in
\eqref{eq:gap}.
\end{proof}

\section{The optimal transverse correction}
\label{sec:fourth}

We retain the notation of Proposition~\ref{prop:expansion} and put
\[
 P=P_v,\qquad \tau=|\alpha\beta|^2,\qquad |v|=1.
\]
The angular frequencies of \(H_{21},H_{12}\) are \(1,-1\). By
\eqref{eq:entries} and angular integration,
\begin{equation}\label{eq:m}
 \E P=0,\qquad \E|P|^2=\tfrac13,\qquad
 m:=\E P^2=\tfrac23\alpha\beta.
\end{equation}

\subsection{The restriction to the kernel}

Since \(R_1(Y)=0\) and a sum of three frequencies in
\(\{-3,3\}\) cannot vanish, \(\avg{F_3(Y)}=0\). Moreover
\[
 \begin{aligned}
 R_2(Y)&=3+3(me^{-6i\theta}+\bar m e^{6i\theta}),\\
 \avg{R_2(Y)^2}&=9+18|m|^2,\qquad
 \avg{R_4(Y)}=9\E|P|^4 .
 \end{aligned}
\]
Writing \(\zeta=\sqrt\rho\,e^{i\varphi}\), we have
\[
 P=\sqrt{\rho/2}\,(\rho-2)(\alpha e^{i\varphi}+\beta e^{-i\varphi}).
\]
The angular average of \(|\alpha e^{i\varphi}+\beta e^{-i\varphi}|^4\)
is \(1+2\tau\), obtained by squaring
\(1+\alpha\bar\beta e^{2i\varphi}+\bar\alpha\beta e^{-2i\varphi}\).
The radial moment formula \(\E\rho^k=k!/3^k\) gives
\[
 \E|P|^4=\frac{1+2\tau}{4}\E[\rho^2(\rho-2)^4]
        =\frac4{27}(1+2\tau).
\]
It follows from \eqref{eq:polynomials} that the quartic coefficient
of \(N(g+sP_vg)\) is
\begin{equation}\label{eq:pure}
 \begin{aligned}
 \tfrac38-\avg{F_4(Y)}
 &=\tfrac38-\tfrac92\E|P|^4+\tfrac18(9+18|m|^2)\\
 &=\tfrac56-\tfrac13\tau .
 \end{aligned}
\end{equation}
Here \(3/8\) comes from \((1+s^2)^{3/2}\).

\subsection{The term linear in the transverse perturbation}

Write \(w=\sum w_{pq}H_{pq}g\) and
\(V=\sum_{p+q=6}w_{pq}H_{pq}\). The following calculation determines
which part of \(w\) can lower the coefficient in \eqref{eq:pure}.

\begin{lemma}\label{lem:mixed}
For \(I=\{(4,2),(2,4),(3,3)\}\) one has
\begin{equation}\label{eq:mixed}
 \begin{aligned}
 \avg{DF_3(Y)[Lw]}
 &=9\Rea\left(\E(P^2\bar V)-\tfrac12 m\,\E\bar V\right)\\
 &=9\Rea\sum_{(p,q)\in I} C_{pq}\overline{w_{pq}},
 \end{aligned}
\end{equation}
where
\begin{equation}\label{eq:coupling}
 C_{42}=\frac{22\sqrt3}{243}\alpha^2,\qquad
 C_{24}=\frac{22\sqrt3}{243}\beta^2,\qquad
 C_{33}=\frac{14}{243}\alpha\beta .
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that \(w\) is a finite sum. Consider a component of
\(B=Lw\) of degree \(n>0\). In the derivative of \(R_3/2\) the
pure cubes give frequencies of magnitude \(6+n\), and terms with
\(Y\bar Y\) give frequencies of magnitude \(n\). The remaining terms
\[
 \tfrac92\E(Y^2\bar B+\bar Y^2B)
\]
retain exactly the degree \(n=6\) after time averaging. Their average
is \(9\Rea\E(P^2\bar V)\). Since \(R_1(Y)=0\), the derivative of
\(-R_1R_2/4\) contributes only \(-R_1(B)R_2(Y)/4\).
The constant part of \(R_2(Y)\) pairs with zero average, and the two
other frequencies give
\[
 -\tfrac94\bigl(m\,\E\bar V+\bar m\,\E V\bigr).
\]
The derivative of \(R_1^3\) vanishes at \(Y\). This proves the first
equality of \eqref{eq:mixed}. The uniform bound on \(\norm Y_{L^6(\mu_3)}\)
and Lemma~\ref{lem:lens} make the averaged derivative continuous in
\(w\in L^2\), so the formula extends to all \(w\in W\).

The angular frequencies of \(P^2\) are \(2,0,-2\). Among the modes
of degree six these select precisely \(I\), and the mean correction
affects only \(H_{33}\). For clarity, the radial integrals used here
and in \eqref{eq:pure} are
\[
 \begin{aligned}
 \E[\rho^2(\rho-2)^4]&=\frac{16}{27},\\
 \E[\rho^2(\rho-2)^2(\rho^2-8\rho+12)]&=\frac{176}{81},\\
 \E[\rho(\rho-2)^2(\rho^3-9\rho^2+18\rho-6)]&=-\frac{20}{81}.
 \end{aligned}
\]
Each follows by substituting \(k!/3^k\) for \(\rho^k\) after
expansion. The frequency-two part of \(P^2\) is
\(\alpha^2\zeta^2(\rho-2)^2/2\). Its pairing with \(H_{42}\) gives
\(C_{42}=\alpha^2(176/81)/(2\sqrt{48})\), and frequency minus two
gives \(C_{24}\) with \(\beta^2\) in place of \(\alpha^2\).
The radial part is \(\alpha\beta\rho(\rho-2)^2\). Using
\(\E H_{33}=(-2/3)^3\) and \eqref{eq:m} we obtain
\[
 C_{33}=\alpha\beta\left[\frac16\left(-\frac{20}{81}\right)
              -\frac13\left(-\frac23\right)^3\right]
       =\frac{14}{243}\alpha\beta .
\]
This proves \eqref{eq:coupling}.
\end{proof}

\subsection{Completion of the square}

\begin{proof}[Proof of \eqref{eq:normal} and Proposition~\ref{prop:local}]
By orthogonality,
\[
 \begin{aligned}
 \norm{g+h}_2^3
 &=(1+s^2+r^2)^{3/2}\\
 &=1+\tfrac32(s^2+r^2)+\tfrac38s^4+
    O\bigl(s^2r^2+r^4+(s^2+r^2)^3\bigr).
 \end{aligned}
\]
Since \(N(g+h)=\norm{g+h}_2^3-\F(g+h)\), subtracting
\eqref{eq:expansion} and using \eqref{eq:gap},
\eqref{eq:pure} and \eqref{eq:mixed} gives
\begin{equation}\label{eq:before}
 \begin{aligned}
 N(g+h)={}&Q(w)-9s^2\Rea\sum_{(p,q)\in I}C_{pq}\overline{w_{pq}}\\
 &+s^4\bigl(\tfrac56-\tfrac13\tau\bigr)
    +O\bigl((s+r)(s^4+r^2)\bigr).
 \end{aligned}
\end{equation}
Indeed, \(s^3r\le s(s^4+r^2)/2\), and the other errors obey the
indicated bound for \(s+r\le1\).

By \eqref{eq:weights} and \eqref{eq:coupling}, in the three coordinates
indexed by \(I\) the centers of the squares are
\[
 s^2\frac{9C_{pq}}{2\lambda_{pq}}
       =s^2\langle Z_v,H_{pq}g\rangle .
\]
Thus the quadratic and linear terms in \eqref{eq:before} sum to
\[
 Q(w-s^2 Z_v)-\frac{81s^4}{4}
        \sum_{(p,q)\in I}\frac{|C_{pq}|^2}{\lambda_{pq}} .
\]
Since \(|\alpha|^4+|\beta|^4=1-2\tau\), the remaining quartic
coefficient is
\begin{equation}\label{eq:reduced}
 \begin{aligned}
 A(v)&=\tfrac56-\tfrac13\tau
  -\frac{81}{4}\left[
    \frac{27}{19}\left(\frac{22\sqrt3}{243}\right)^2(1-2\tau)
    +\frac{27}{5}\left(\frac{14}{243}\right)^2\tau\right]\\
 &=\frac{43}{342}+\frac{1844}{2565}\tau
  =\frac{43}{342}+\frac{461}{2565}|v\cdot v|^2 .
 \end{aligned}
\end{equation}
This proves \eqref{eq:normal}, including the case \(s=0\).

Set \(M=\sup_{|v|=1}\norm{Z_v}_2<\infty\). We have
\[
 \begin{aligned}
 r^2&\le2\norm{w-s^2Z_v}_2^2+2M^2s^4,\\
 \norm{w-s^2Z_v}_2^2&\le2r^2+2M^2s^4 .
 \end{aligned}
\]
Since \(A(v)\ge43/342\) and \(A\) is bounded on the unit sphere,
\eqref{eq:gap} shows that \(s^4 A(v)+Q(w-s^2Z_v)\) is bounded
above and below by positive multiples of \(s^4+r^2\). Absorbing the
error in \eqref{eq:normal} for small \(s+r\) and dividing by
\((1+s^2+r^2)^{3/2}\) proves \eqref{eq:local}.
Lemma~\ref{lem:projection} then gives strict local maximality
modulo symmetries.
\end{proof}

\section{Sharp asymptotics and classification}\label{sec:classification}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:projection} gives the normalization for all sufficiently
large \(j\), with \(\norm{h_j}_2\to0\) by \eqref{eq:dist}.
We suppress the index and put
\(\delta^2=\norm h_2^2=s^2+r^2\), where \(r=\norm w_2\).
The exact quotient is
\begin{equation}\label{eq:ratio}
 \frac{D(f)}{d(f)^4}
 =\frac{(1+\delta^2)^{1/2}}{\delta^4}\,N(g+h).
\end{equation}

Suppose first that the quotient stays bounded above. By
\eqref{eq:local} and \eqref{eq:dist},
\[
 r^2\le C D(g+h)\le C' d(f)^4\le C'\delta^4 .
\]
Hence \(s^2=\delta^2+O(\delta^4)>0\) eventually and \(r=O(s^2)\).
For any fixed \(B_0>0\), on the region \(s>0\), \(r\le B_0s^2\)
the error in \eqref{eq:normal} is \(O_{B_0}(s^5)\), and
\[
 \frac{(1+\delta^2)^{1/2}s^4}{\delta^4}
 =\frac{(1+s^2+r^2)^{1/2}}{(1+r^2/s^2)^2}
 =1+O_{B_0}(s^2).
\]
Also \(Q(w/s^2-Z_v)\le\tfrac32(B_0+M)^2\) by \eqref{eq:gap},
where \(M=\sup_{|v|=1}\norm{Z_v}_2\). Thus \eqref{eq:normal}
and \eqref{eq:ratio} give, uniformly in this region,
\begin{equation}\label{eq:excess}
 \frac{D(f)}{d(f)^4}
 =\frac{43}{342}+\frac{461}{2565}|v\cdot v|^2
       +Q\left(\frac{w}{s^2}-Z_v\right)+O_{B_0}(s).
\end{equation}

If the lower bound in \eqref{eq:limit} failed, there would be a
sequence with \(0<d(f_j)\to0\) and quotients bounded above by a
constant strictly smaller than \(43/342\). This contradicts
\eqref{eq:excess} and the nonnegativity of \(Q\).
For the reverse bound take
\[
 f_s=g+sH_{21}g+s^2\frac{11\sqrt3}{19}H_{42}g,\qquad s>0.
\]
These data correspond to \(v=v_*\), \(w=s^2Z_{v_*}\), and
\(v_*\cdot v_*=0\). Since \(f_s-g\perp T\), the converse in
Lemma~\ref{lem:projection} gives \(0<d(f_s)\to0\) as \(s\downarrow0\).
Equation \eqref{eq:excess} yields the limiting quotient \(43/342\),
which proves \eqref{eq:limit}.

For any sequence attaining the limit, both nonnegative excess terms
in \eqref{eq:excess} tend to zero. The lower bound in \eqref{eq:gap}
then gives \eqref{eq:criteria}. Conversely, eventual positivity of
\(s_j\) and \eqref{eq:criteria} imply \(r_j=O(s_j^2)\).
The upper bound in \eqref{eq:gap} makes the quadratic term in
\eqref{eq:excess} tend to zero, proving sufficiency.

Finally, \(2|\alpha_j\beta_j|\to0\) and
\(|\alpha_j|^2+|\beta_j|^2=1\) imply that the smaller modulus tends
to zero. The reflection \(x_2\mapsto-x_2\) interchanges the two
coefficients, and the substitution \(\zeta\mapsto e^{i\varphi}\zeta\)
multiplies them by \(e^{i\varphi}\) and \(e^{-i\varphi}\),
respectively. The angular frequencies \(2,-2,0\) in \eqref{eq:Z}
show that \(Z_v\) transforms by the same change of \(v\).
Putting the larger coefficient first and rotating it to the positive
real axis gives \((\alpha_j,\beta_j)\to(1,0)\), or \(v_j\to v_*\).
Continuity of \eqref{eq:Z} gives the asserted limit for \(w_j/s_j^2\).
Conversely these two limits imply \eqref{eq:criteria} in the changed
coordinates, hence also in the original coordinates by orthogonal
invariance.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}